\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Free minimal actions of countable locally polycyclic groups on the Cantor set are orbit equivalent to Z-actions},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\RR}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\seqs}{\{0,1\}^{\NN}}

\title{Free minimal actions of countable locally polycyclic groups\\ on the Cantor set are orbit equivalent to \(\ZZ\)-actions}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Giordano, Putnam and Skau, and Boyle, asked whether all free minimal actions of countably infinite amenable groups on the Cantor set are orbit equivalent to actions of \(\ZZ\). Giordano, Matui, Putnam and Skau proved this for finitely generated abelian groups. We prove it for all countably infinite groups whose finitely generated subgroups are virtually polycyclic, in particular for all abelian and all locally nilpotent groups. So two such actions, also of different groups, are orbit equivalent if and only if a homeomorphism carries the invariant probability measures of one onto those of the other.

We deduce this from a criterion. If a free minimal action of a countable group on the Cantor set has clopen F\o lner tilings, then it is orbit equivalent to an action of \(\ZZ\) if and only if its orbit relation embeds continuously into the relation \(E_0\) of eventual equality of binary sequences. Such embeddings are known for many groups from the study of hyperfinite Borel equivalence relations. The main step is an absorption theorem for minimal AF equivalence relations. Let \(P\) be such a relation, let \(Y\) be a closed set that has measure zero for all \(P\)-invariant probability measures, and let \(Q\) be an equivalence relation on \(Y\) that contains the restriction of \(P\) and embeds continuously into \(E_0\). Then the equivalence relation that is generated by \(P\) and \(Q\) is isomorphic to \(P\). This theorem also leads to a short proof of the theorem of Giordano, Putnam and Skau that the minimal actions of \(\ZZ\) on the Cantor set are classified up to orbit equivalence by their invariant measures.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The results}

A \emph{Cantor set} is a nonempty compact metrizable totally disconnected space without isolated points. An action of a countable group \(G\) on a Cantor set \(X\) by homeomorphisms is \emph{minimal} if all orbits are dense, and \emph{free} if only the neutral element has fixed points. Let \(R_G\) be the relation of lying in the same orbit and \(M(G)\) the set of the \(G\)-invariant Borel probability measures on \(X\); for a homeomorphism \(T\) we write \(R_T\) and \(M(T)\). Two equivalence relations \(R\) on \(X\) and \(S\) on \(Y\) are \emph{isomorphic}, \(R\cong S\), if a homeomorphism of \(X\) onto \(Y\) carries the classes of \(R\) onto those of \(S\), and two actions are \emph{orbit equivalent} if their orbit relations are isomorphic.

Let \(E_0\) be the equivalence relation on \(\seqs\) for which two sequences are equivalent if they are equal from some place on. We say that an equivalence relation \(R\) on a space \(X\) \emph{embeds continuously into \(E_0\)} if there is a continuous injective map \(f:X\to\seqs\) such that \((x,y)\in R\) if and only if \((f(x),f(y))\in E_0\).

An action of a countable group \(G\) on a Cantor set \(X\) is \emph{almost finite} if for every finite \(K\subseteq G\) and every \(\eps>0\) there are finite sets \(F_1,\dots,F_m\subseteq G\) with \(|KF_j\setminus F_j|\le\eps|F_j|\) and clopen sets \(C_1,\dots,C_m\subseteq X\) such that every point of \(X\) is of the form \(gx\) with \(g\in F_j\), \(x\in C_j\) for exactly one triple \((j,g,x)\).

\begin{maintheorem}\label{thm:A}
Let the action of a countably infinite group \(G\) on a Cantor set \(X\) be free, minimal and almost finite. There is a minimal homeomorphism of \(X\) with the same orbits as \(G\) if and only if \(R_G\) embeds continuously into \(E_0\).
\end{maintheorem}

Only amenable groups can have almost finite actions. In the other direction Glasner and Liu \cite[Theorem~E]{GlL26} have recently shown that all free actions of countably infinite amenable groups on Cantor sets are almost finite; see \cite[Theorem~10.2]{Ker20} for the definition used here. For many groups this was known before, and in our theorems we shall not use this result. If the action is almost finite, then in any case only null sets are in question: there is a minimal homeomorphism \(T\) of \(X\) with \(M(T)=M(G)\) such that every orbit of \(T\) is contained in an orbit of \(G\), and equal to it outside of a \(G\)-invariant set that has measure zero for all \(\mu\in M(G)\) (Remark~\ref{r:nullset}).

Let \(H\) be a countable group that acts freely on \(X\). The action has \emph{dynamic asymptotic dimension} at most \(d\) in the sense of Guentner, Willett and Yu \cite{GWY17} if for every finite set \(K\subseteq H\) there are open sets \(U_0,\dots,U_d\) that cover \(X\) and a finite set \(F\subseteq H\) such that for every \(i\) and every chain \(x_0,\dots,x_m\) in \(U_i\) with \(x_j\in Kx_{j-1}\) for all \(j\) we have \(x_m\in Fx_0\).

\begin{maintheorem}\label{thm:B}
Let \(G\) be a countably infinite amenable group that acts freely and minimally on a Cantor set \(X\). Suppose that for every finitely generated subgroup \(H\) of \(G\) the action of \(H\) on \(X\) has finite dynamic asymptotic dimension. Then there is a minimal homeomorphism of \(X\) with the same orbits as \(G\).
\end{maintheorem}

By a theorem of Conley, Jackson, Marks, Seward and Tucker-Drob \cite[Theorem~1.3]{CJMST} all free actions of a group \(H\) on Cantor sets have finite dynamic asymptotic dimension if \(H\) is virtually polycyclic, or more generally virtually solvable with finite Pr\"ufer rank, or if \(H\) is the lamplighter group. A group has finite Pr\"ufer rank if there is a \(k\) such that all its finitely generated subgroups are generated by \(k\) elements.

\begin{maincorollary}\label{cor:C}
Let \(G\) be a countably infinite group all of whose finitely generated subgroups are virtually polycyclic. For every free minimal action of \(G\) on a Cantor set there is a minimal homeomorphism with the same orbits. If \(G\) is abelian, then this holds for all minimal actions of \(G\) on Cantor sets.
\end{maincorollary}

The assumption is satisfied for all countably infinite groups that are abelian or locally nilpotent, and for infinite finitely generated groups of polynomial growth, by Gromov's theorem. The corollary also holds for the lamplighter group, and for all countably infinite groups whose finitely generated subgroups are virtually solvable with finite Pr\"ufer rank, for example for the Baumslag--Solitar groups \(BS(1,n)\).

Together with the classification of the minimal homeomorphisms by Giordano, Putnam and Skau \cite[Theorem~2.2]{GPS95} we get a classification. In Section~\ref{sec:GPS} we give a short proof of their theorem.

\begin{maincorollary}\label{cor:D}
For \(i=1,2\) let the group \(G_i\) act on the Cantor set \(X_i\) as in Theorem~\textup{\ref{thm:B}}. The two actions are orbit equivalent if and only if there is a homeomorphism of \(X_1\) onto \(X_2\) that carries \(M(G_1)\) onto \(M(G_2)\).
\end{maincorollary}

For example, if each of the two actions has only one invariant probability measure, \(\mu_1\) and \(\mu_2\), then they are orbit equivalent if and only if the sets \(\{\mu_i(U):U\subseteq X_i\text{ clopen}\}\), \(i=1,2\), are equal; compare \cite[Corollary~1 of Theorem~2.2]{GPS95}. The growth of the groups and their dimensions play no role. It follows with \cite[Proposition~1.12]{GPS99} that every homeomorphism of \(X_1\) onto \(X_2\) that carries \(M(G_1)\) onto \(M(G_2)\) is a uniform limit of orbit equivalences.

These results are special cases of theorems on \'etale equivalence relations. The definitions are recalled in Section~\ref{sec:prelim}. An \'etale equivalence relation is called \emph{AF} if it is the union of an increasing sequence of compact open subrelations, and an equivalence relation is called \emph{affable} \cite{GPS04} if it is isomorphic to an AF relation. By \cite[Theorems~4.8 and~4.16]{GPS04} the minimal affable relations on Cantor sets are, up to isomorphism, the orbit relations of the minimal homeomorphisms.

\begin{maintheorem}\label{thm:E}
Let \(R\) be a minimal \'etale equivalence relation on a Cantor set that is almost finite. Then \(R\) is affable if and only if \(R\) embeds continuously into \(E_0\). This is the case if \(R\) is the union of an increasing sequence of open subrelations with finite dynamic asymptotic dimension.
\end{maintheorem}

Theorem~\ref{thm:E} also applies to relations that do not come from group actions. For example, let \(X\) be a flat Cantor transversal of a free minimal action of \(\RR^d\) in the sense of \cite[Definition~2.1]{GMPS10}. The relation of lying in the same orbit is a minimal \'etale equivalence relation on \(X\). It is almost finite by \cite[Remark~6.4]{Mat12}, and it has dynamic asymptotic dimension at most \(d\) by a theorem of Austad and B\"onicke \cite[Theorem~A]{AuB26} on relations of polynomial growth. So Theorem~\ref{thm:E} contains the main theorem of \cite{GMPS10}, that this relation is affable.

For an equivalence relation \(P\) on \(X\) and an equivalence relation \(Q\) on a subset \(Y\) we write \(P|_Y=P\cap(Y\times Y)\), and we denote by \(P\vee Q\) the equivalence relation on \(X\) that is generated by \(P\) and \(Q\). The main step in the proof is the following theorem.

\begin{maintheorem}\label{thm:F}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), let \(Y\subseteq X\) be a closed set with \(\mu(Y)=0\) for all \(P\)-invariant probability measures \(\mu\), and let \(Q\) be an equivalence relation on \(Y\) that contains \(P|_Y\) and embeds continuously into \(E_0\). Then \(P\vee Q\cong P\).
\end{maintheorem}

Theorems of this kind are called \emph{absorption theorems}. They are due to Giordano, Putnam and Skau \cite[Theorem~4.18]{GPS04}, to the same authors with Matui \cite{GMPS08a}, and for minimal AF relations in the most general form to Matui \cite[Theorem~3.2]{Mat08}; see also \cite{Mel26}, and \cite[Theorem~7.6 and Proposition~7.8]{ELN26} for AF relations that are not minimal. In Matui's theorem \(P|_Y\) is \'etale with the topology of \(P\), \(Q\) is AF, and the inclusion of \(P|_Y\) into \(Q\) is continuous. Here we do not need any relation between \(Y\), \(Q\) and the topology of \(P\). For example, one can glue any countably many pairs of classes of \(P\) together, wherever they lie (Corollary~\ref{c:pairs}), and there is a version for countably many closed null sets (Corollary~\ref{c:countable}). AF relations embed continuously into \(E_0\) (Lemma~\ref{l:AFinE0}; the proof holds for all compact metrizable totally disconnected spaces). So Matui's relations \(Q\) satisfy the condition in Theorem~\ref{thm:F}. Since \(Q\) contains \(P|_Y\), the restriction of \(P\vee Q\) to \(Y\) is \(Q\), and so the condition is not only sufficient but also necessary for \(P\vee Q\) to be affable. If one glues with an equivalence relation \(Q_0\) that does not contain \(P|_Y\), then the condition has to be satisfied by \(Q=P|_Y\vee Q_0\). It is not enough that \(P|_Y\) and \(Q_0\) satisfy it: they can be isomorphic to the orbit relations of the two factors of a free action of \(\ZZ/2*\ZZ/3\) that preserves a probability measure, and then \(Q\) is not even hyperfinite.

\subsection{What was known}

Dye's theorem and the theorems of Ornstein and Weiss and of Connes, Feldman and Weiss say that all free ergodic actions of countably infinite amenable groups that preserve a probability measure on a space without atoms are orbit equivalent, up to null sets. Giordano, Putnam and Skau \cite[Section~1]{GPS04} named it as their ultimate goal to attack the question whether free minimal actions of countable amenable groups on the Cantor set are orbit equivalent to minimal actions of \(\ZZ\), and they note that this is so for locally finite groups. Boyle \cite[Question~23.3]{Boy08} asked it for all minimal actions. For \(\ZZ^2\) the answer is due to Giordano, Matui, Putnam and Skau \cite{GMPS08b}, for all finitely generated abelian groups to the same authors \cite{GMPS10}. For other groups the question has been called open by Schneider and Seward \cite[Section~1]{ScS24} and by Melleray \cite[Section~1]{Mel25}. Alcalde Cuesta, Lozano Rojo and Mart\'inez \cite{ACLM21} call the positive answer a conjecture of Giordano, Putnam and Skau. They describe minimal \'etale equivalence relations that come from solvable Lie groups and are amenable, but not affable, because they have no invariant probability measure; almost finite relations always have one. Glasner and Liu \cite[Theorem~C]{GlL26} have shown recently that for every minimal action of a countably infinite amenable group \(G\) on a Cantor set \(X\) there is a minimal homeomorphism \(T\) of \(X\) with \(M(T)=M(G)\).

Boykin and Jackson \cite{BoJ06} constructed continuous embeddings into \(E_0\) for the orbit relations of all homeomorphisms of zero-dimensional Polish spaces, see \cite[Section~1]{KaJ26}; this contains the ``only if'' part of Theorem~\ref{thm:A}. Gao and Jackson \cite[Theorem~8.5]{GaJ15} constructed them for all free continuous actions of countable abelian groups on such spaces, and Schneider and Seward \cite[Theorem~1.2]{ScS24} for those of all countable locally nilpotent groups. Schneider and Seward write that they are unable to answer the question on orbit equivalence for nilpotent groups; with Theorem~\ref{thm:A} their theorem gives the answer. Conley and others \cite{CJMST} found a much shorter way to such results with the notion of asymptotic dimension, in the Borel setting. Kang and Jackson \cite{KaJ26} have recently carried it over to continuous actions; by their Corollary~2.37 the embeddings exist for all free continuous actions of countable locally polycyclic groups on zero-dimensional spaces. We give a short proof for \'etale equivalence relations in Section~\ref{sec:dimension}. Kang and Jackson \cite[Question~2.10]{KaJ26} ask whether for all continuous actions of countable amenable groups on zero-dimensional spaces the orbit relation embeds continuously into \(E_0\), and \cite[Question~2.9]{KaJ26} whether there always is a continuous action of \(\ZZ\) with the same orbits; they note that a positive answer to the second question gives one to the first. By Theorem~\ref{thm:A} and the theorem of Glasner and Liu the two questions have the same answer for every free minimal action on a Cantor set, and for these actions the second one is the question of Giordano, Putnam and Skau. Groups for which we do not know the answer are, for example, \(\ZZ\wr\ZZ\) and the Grigorchuk group, which are not unions of increasing sequences of subgroups of finite asymptotic dimension \cite[Section~7]{CJMST}.

A positive answer implies that these orbit relations are hyperfinite, without any null sets. Whether this is so for all Borel actions of countable amenable groups is an open question of Weiss; see \cite{CJMST,GMRS26}. In the Borel setting the counterpart of Theorem~\ref{thm:A} is a theorem of Dougherty, Jackson and Kechris \cite{DJK94}: a Borel equivalence relation with countable classes is the orbit relation of a Borel action of \(\ZZ\) if and only if it embeds into \(E_0\) by a Borel map.

\subsection{The idea of the proof}\label{sec:idea}

Let \(R\) be the orbit relation of an action as in Theorem~\ref{thm:A}. Clopen F\o lner tilings of the orbits that become coarser and coarser give a minimal AF relation \(P\subseteq R\): two points are equivalent if they lie in the same tile of one of the tilings. For \(g\in G\) the points \(x\) and \(gx\) are not equivalent for \(P\) only if \(x\) lies near the boundary of its tile in every tiling. The set of these \(x\) is closed and has measure zero for all invariant measures. So \(R\) arises from \(P\) if one glues classes together along a closed null set \(Y\), that is, \(R=P\vee R|_Y\). (If \(G\) is not finitely generated, then there are infinitely many such sets, and we first move them to small disjoint places.)

The set \(Y\) is complicated. For an action of \(\ZZ^d\), for example, there are orbits in which up to \(d+1\) classes of \(P\) come together, along pieces of all dimensions less than \(d\). In \cite{GMPS10} the classes are glued together in \(d\) steps, and for each step an absorption theorem is used, for relations that have to be \'etale on certain closed sets. This requires tilings with a controlled geometry. Theorem~\ref{thm:F} makes it possible to do everything in one step and to forget the geometry.

Its proof has two parts. In Section~\ref{sec:splitting} we split the classes of \(P\) along \(Y\). We find a minimal AF relation \(P'\subseteq P\) such that every class of \(P'\) meets \(Y\) in at most one point and \(P=P'\vee P|_Y\). If \(P|_Y\) is \'etale, then this is a theorem of Matui \cite[Theorem~2.1]{Mat08}. In general one sees only late in the construction whether a class of \(P\) meets \(Y\) in many points, in one point, or not at all, and one has to join parts of the class again whenever a point of \(Y\) that seemed to be there turns out not to exist. So \(P\vee Q=P'\vee Q\). The second part is the idea of the known absorption theorems, a version of Hilbert's hotel (Figure~\ref{fig:hotel}). Every minimal AF relation contains copies of \(E_0\). Since \(Q\) embeds into \(E_0\), we find copies \(Q_1,Q_2,\dots\) of \(Q\) in \(P'\) on disjoint closed sets \(Y_1,Y_2,\dots\) that converge to a point. We split again and get a minimal AF relation \(P''\) for which every class meets \(Y_0\cup Y_1\cup Y_2\cup\cdots\), \(Y_0=Y\), in at most one point. Now \(P'\) arises from \(P''\) by gluing with \(Q_1,Q_2,\dots\), and \(P'\vee Q\) arises from \(P''\) by gluing with \(Q_0,Q_1,Q_2,\dots\), \(Q_0=Q\). By a version of Krieger's theorem the homeomorphisms \(Y_i\to Y_{i+1}\) extend to one homeomorphism of \(X\) that carries \(P''\) onto itself. It carries \(P'\vee Q\) onto \(P'\). So \(P\vee Q\cong P'\), and the same argument with \(P|_Y\) in place of \(Q\) gives \(P\cong P'\).

For the classification in Section~\ref{sec:GPS} we glue countably many pairs of classes of a minimal AF relation together such that any two clopen sets with the same measures can be mapped onto each other inside the new relation. By Theorem~\ref{thm:F} this does not change the relation up to isomorphism, wherever these pairs lie. Two relations with this property and with the same invariant measures are easily compared, by a back-and-forth argument.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=11mm,y=9mm,>=stealth]
\foreach \p/\w/\n in {0/1.5/0,2.4/1.15/1,4.4/.9/2,6.05/.7/3,7.4/.5/4}{
  \filldraw[fill=black!7,draw=black!60] (\p,0) rectangle ++(\w,1);
  \draw[black!75] (\p+.2*\w,.5) -- (\p+.8*\w,.5);
  \foreach \q in {.2,.5,.8} \fill (\p+\q*\w,.5) circle (.045);
  \node[below] at (\p+.5*\w,0) {\small\(Y_{\n}\)};
}
\foreach \a/\b in {.75/2.975,2.975/4.85,4.85/6.4,6.4/7.65}
  \draw[->] (\a,1.12) .. controls +(0.35,.55) and +(-.35,.55) .. (\b,1.12);
\node at (8.45,.5) {\(\cdots\)};
\fill (9.2,.5) circle (.045) node[below=3mm] {\small\(x_\infty\)};
\end{tikzpicture}
\caption{Hilbert's hotel. On \(Y_i\) classes are glued together by a copy \(Q_i\) of \(Q\). If one moves every \(Y_i\) to \(Y_{i+1}\), then the gluing on \(Y_0=Y\) disappears.}
\label{fig:hotel}
\end{figure}

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its results have not yet been reviewed and understood in full by a human reader.

\section{Preliminaries}\label{sec:prelim}

\subsection{\'Etale equivalence relations}\label{sec:etale}

Let \(X\) be a Cantor set. An \emph{\'etale equivalence relation} on \(X\) is an equivalence relation \(R\subseteq X\times X\) with a locally compact, \(\sigma\)-compact Hausdorff topology, finer than the topology of \(X\times X\), such that \((x,y)\mapsto(y,x)\) and the partial multiplication \(((x,y),(y,z))\mapsto(x,z)\) are continuous and the two projections of \(R\) to \(X\) are local homeomorphisms. If a countable group \(G\) acts freely on \(X\), then \(R_G\) with the topology of \(G\times X\) is an \'etale equivalence relation, where \((g,x)\) corresponds to \((gx,x)\). We write \(R[x]\) for the class of \(x\), and \(R[B]=\bigcup_{x\in B}R[x]\) for \(B\subseteq X\). The relation is \emph{minimal} if all classes are dense. The diagonal \(\Delta\) is compact and open in \(R\).

For \(K,L\subseteq R\) and \(x\in X\) let \(Kx=\{y\in X:(y,x)\in K\}\), and let \(KL\) be the set of all products, so that \(KLx=\bigcup_{y\in Lx}Ky\). If \(K\) and \(L\) are compact and open, then so is \(KL\). For compact \(K\) the numbers \(|Kx|\) are bounded. A \emph{ball} is a compact open set \(K\subseteq R\) with \(\Delta\subseteq K=K^{-1}\). Every compact subset of \(R\) is contained in a ball. If \(B\subseteq X\) is clopen, then so is \(KB=\bigcup_{x\in B}Kx\). In the case \(R=R_G\) one can think of a finite symmetric subset of \(G\) that contains the neutral element.

A \emph{tiling} is a compact open equivalence relation \(\cT\subseteq R\). Its classes \(\cT x\), the \emph{tiles}, are finite and have a bounded size. We fix an embedding of \(X\) into \(\RR\), which gives an order of \(X\). The first point \(b_\cT(x)\) of \(\cT x\) depends continuously on \(x\), and \((b_\cT(x),x)\in\cT\). For a ball \(K\) and \(\eps>0\) a finite set \(s\subseteq X\) is called \emph{\((K,\eps)\)-invariant} if at most \(\eps|s|\) points \(x\in s\) do not satisfy \(Kx\subseteq s\).

The relation \(R\) is \emph{almost finite} \cite[Definition~6.2]{Mat12} if for every ball \(K\) and every \(\eps>0\) there is a tiling all of whose tiles are \((K,\eps)\)-invariant. (Matui requires \(|Ks\setminus s|<\eps|s|\) for all tiles \(s\), where \(Ks=\bigcup_{x\in s}Kx\). This is equivalent, since the numbers \(|Kx|\) are bounded.) For \(R=R_G\) this is the definition in the introduction. It has \emph{dynamic asymptotic dimension} at most \(d\) \cite[Definition~5.1]{GWY17} if for every ball \(K\) there are open sets \(U_0,\dots,U_d\) that cover \(X\) such that for every \(i\) the equivalence relation on \(U_i\) that is generated by \(K\cap(U_i\times U_i)\) is contained in a compact subset of \(R\). Since \(X\) is compact and totally disconnected, we can replace the \(U_i\) by smaller clopen sets that still cover \(X\).

\begin{lemma}\label{l:coarser}
Let \(R\) be almost finite, \(\cT\) a tiling, \(K\) a ball and \(\eps>0\). There is a tiling \(\cT'\supseteq\cT\) all of whose tiles are \((K,\eps)\)-invariant.
\end{lemma}

\begin{proof}
Let \(b=b_\cT\), let \(c\) be the largest size of a tile of \(\cT\), let \(\delta>0\) with \((1+c)\delta\le\eps(1-\delta)\), and let \(\cW\) be a tiling whose tiles are \((\cT K\cT,\delta)\)-invariant. Let \(\cT'\) be the set of all \((x,y)\in R\) with \((b(x),b(y))\in\cW\). This is a tiling that contains \(\cT\), and its tiles are the sets \(s=\{x:b(x)\in w\}\) that are not empty, where \(w\) is a tile of \(\cW\). Let \(w^\circ\) be the set of all \(x\in w\) with \(\cT K\cT x\subseteq w\). If \(x\in w^\circ\) and \(y\in Kx\), then \(b(y)\in\cT Kx\subseteq w\). So \(Kx\subseteq s\), and in particular \(w^\circ\subseteq s\). If \(x\in s\setminus w^\circ\) and \(x\notin w\), then \(b(x)\in w\setminus w^\circ\), since \(x\in\cT b(x)\). So \(s\setminus w^\circ\) has at most \((1+c)|w\setminus w^\circ|\le(1+c)\delta|w|\) elements, while \(|s|\ge|w^\circ|\ge(1-\delta)|w|\). Hence \(s\) is \((K,\eps)\)-invariant.
\end{proof}

\subsection{AF relations}\label{sec:AF}

A \emph{tower} \(S\) in \(X\) consists of disjoint nonempty clopen sets \(A_1,\dots,A_k\), its \emph{floors}, and homeomorphisms \(\tau_{ij}:A_j\to A_i\) with \(\tau_{ij}\tau_{jl}=\tau_{il}\) for all \(i,j,l\). Its \emph{fibres} are the sets \(\{\tau_{11}(x),\dots,\tau_{k1}(x)\}\) with \(x\in A_1\). We write \(|S|=k\). A \emph{tower partition} is a finite set \(\cS\) of towers whose floors form a partition of \(X\), and \(R(\cS)\) is the equivalence relation whose classes are the fibres of its towers; we also call them the fibres of \(\cS\). A tower partition \(\cS'\) \emph{refines} \(\cS\) if for every \(S\in\cS\) with floors \(A_i\) and maps \(\tau_{ij}\) and every floor \(B\) of a tower \(S'\in\cS'\) that meets \(A_j\) we have \(B\subseteq A_j\), the sets \(\tau_{ij}(B)\), \(1\le i\le k\), are floors of \(S'\), and the restrictions of the \(\tau_{ij}\) are maps of \(S'\). We call the set of these \(k\) floors a \emph{copy} of \(S\) in \(S'\). So the floors of \(S'\) are divided into copies of towers of \(\cS\), and \(R(\cS)\subseteq R(\cS')\).

We say that a sequence \(\cS_0,\cS_1,\dots\) of tower partitions, each of which refines the one before, \emph{defines} the relation \(P=\bigcup_nR(\cS_n)\) if the maximal diameter of the floors of \(\cS_n\) tends to \(0\). Then every subsequence defines \(P\), too. The \emph{AF relations} on \(X\) are the relations that are defined by such sequences. These are the \'etale equivalence relations on \(X\) that are the union of an increasing sequence of compact open subrelations \cite[Theorem~3.9]{GPS04}. A Borel probability measure \(\mu\) on \(X\) is \emph{\(P\)-invariant} if \(\mu(\tau(B))=\mu(B)\) for all maps \(\tau\) of towers of the \(\cS_n\) and all clopen subsets \(B\) of their domains. A closed set \(Y\subseteq X\) is \emph{\(P\)-null} if \(\mu(Y)=0\) for all \(P\)-invariant probability measures \(\mu\), and \emph{\(P\)-sparse} if every class of \(P\) meets \(Y\) in at most one point.

\begin{lemma}\label{l:basic}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), defined by \(\cS_0,\cS_1,\dots\), and let \(Y\subseteq X\) be closed and \(P\)-null.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(n\) there is an \(H\) such that for all sufficiently large \(N\) every fibre \(c\) of \(\cS_N\) has at least \(|c|/H\) points in every floor of \(\cS_n\). The smallest size of a fibre of \(\cS_N\) tends to infinity with \(N\).
\item For every \(\eta>0\) and all sufficiently large \(N\) at most \(\eta|S|\) floors of a tower \(S\in\cS_N\) meet \(Y\).
\item Every closed \(P\)-sparse set is \(P\)-null.
\item If \(V\subseteq X\) is a nonempty clopen set, then there is a homeomorphism \(g\) of a clopen neighbourhood of \(Y\) onto a clopen subset of \(V\) such that \((x,g(x))\in P\) for all \(x\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every class of \(P\) meets every floor of \(\cS_n\). Since \(X\) is compact, there is an \(m\ge n\) such that every fibre of \(\cS_m\) meets every floor of \(\cS_n\). Let \(H\) be the largest size of a fibre of \(\cS_m\). For \(N\ge m\) every fibre of \(\cS_N\) is a disjoint union of fibres of \(\cS_m\), and the first statement follows. The second one follows, because the number of the floors of \(\cS_n\) tends to infinity with \(n\).

(b) Let \(W_N\) be the union of the floors of \(\cS_N\) that meet \(Y\). These clopen sets decrease, and their intersection is \(Y\). Suppose that for infinitely many \(N\) there is a fibre \(c_N\) of \(\cS_N\) with more than \(\eta|c_N|\) points in \(W_N\). Let \(\mu\) be a limit point of the uniform probability measures on these sets \(c_N\). It is \(P\)-invariant, since \(c_N\) is a union of fibres of \(\cS_n\) for \(n\le N\), and \(\mu(W_n)\ge\eta\) for all \(n\). So \(\mu(Y)\ge\eta\), a contradiction.

(c) Let \(Z\) be closed and sparse, and let \(A_1,\dots,A_k\) be the floors of a tower of \(\cS_N\) and \(\tau_{ij}\) its maps. The sets \(\tau_{1i}(Z\cap A_i)\) are disjoint subsets of \(A_1\), and so \(\mu(Z\cap\bigcup_iA_i)\le\mu(A_1)=\frac1k\mu(\bigcup_iA_i)\) for every \(P\)-invariant \(\mu\). By (a) \(\mu(Z)=0\).

(d) For large \(n\) the set \(V\) contains a floor of \(\cS_n\). By (a) and (b) there is an \(N\) such that \(V\) is a union of floors of \(\cS_N\) and in every tower of \(\cS_N\) the number of the floors that meet \(Y\) is not larger than the number of the floors in \(V\). So we can map the floors that meet \(Y\) onto different floors in \(V\) by maps of the towers.
\end{proof}

We need the following extension of a theorem of Krieger \cite[Theorem~3.5]{Kri80}. It is a special case of the key lemma in \cite[Lemma~4.15]{GPS04}. In the form given here it is proved in \cite[Theorem~3.11]{MeR23}, for ample groups; the relation \(P\) is the orbit relation of the ample group of the homeomorphisms that are given by maps of towers of some \(\cS_n\) on its floors. The appendix of \cite{Mel26} corrects the proofs of two other theorems of \cite{MeR23}. This one is not affected, and \cite[Theorem~4.1]{Mel26} is a more general form of it.

\begin{theorem}[Krieger; Giordano, Putnam, Skau; Melleray, Robert]\label{t:extension}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), let \(L,L'\subseteq X\) be closed and \(P\)-sparse, and let \(\sigma\) be a homeomorphism of \(L\) onto \(L'\). There is a homeomorphism \(h\) of \(X\) that coincides with \(\sigma\) on \(L\) and carries the classes of \(P\) onto the classes of \(P\).
\end{theorem}

\subsection{Embeddings into \texorpdfstring{\(E_0\)}{E0}}

Let \(V_1,V_2,\dots\) be finite sets. If we replace the elements of \(V_n\) by different words of the same length in the letters \(0\) and \(1\), then we get a continuous injective map of \(\prod_nV_n\) into \(\seqs\), and two sequences in \(\prod_nV_n\) are equal from some place on if and only if their images are. So it is enough to find an embedding into the relation of eventual equality on such a product.

\begin{lemma}\label{l:AFinE0}
Every AF relation on a Cantor set embeds continuously into \(E_0\).
\end{lemma}

\begin{proof}
Let \(P\) be defined by \(\cS_0,\cS_1,\dots\). For \(x\in X\) let \(v_0(x)\) be the floor of \(\cS_0\) that contains \(x\), and for \(n\ge1\) let \(v_n(x)\) be the copy of a tower of \(\cS_{n-1}\) in a tower of \(\cS_n\) to which the floor of \(\cS_n\) that contains \(x\) belongs. The map \(f=(v_0,v_1,\dots)\) into a product of finite sets is continuous. If \(x\) and \(y\) lie in the same fibre of \(\cS_n\), then \(v_m(x)=v_m(y)\) for all \(m>n\). Conversely let \(v_m(x)=v_m(y)\) for all \(m>n\). Then \(x\) and \(y\) lie in the same tower of \(\cS_n\). Let \(y'\) be the point in the fibre of \(\cS_n\) through \(x\) that lies in the same floor of \(\cS_n\) as \(y\). Then \(v_m(y')=v_m(x)=v_m(y)\) for all \(m>n\). A floor of \(\cS_m\) is determined by the copy to which it belongs and by the floor of \(\cS_{m-1}\) in which it is contained. So \(y'\) and \(y\) lie in the same floor of \(\cS_m\) for all \(m\ge n\), and \(y'=y\). If also \(v_0(x)=v_0(y)\) and \(n=0\), then we can take \(y'=x\), and so \(f\) is injective.
\end{proof}

\section{Splitting along closed null sets}\label{sec:splitting}

\begin{proposition}\label{p:splitting}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), and let \(Y\subseteq X\) be a closed \(P\)-null set. There is a minimal AF relation \(P'\subseteq P\) for which \(Y\) is sparse and \(P=P'\vee P|_Y\).
\end{proposition}

\begin{proof}
Let \(P\) be defined by \(\cS_0,\cS_1,\dots\). We say that a floor is \emph{marked} if it meets \(Y\). If a floor of \(\cS_{n+1}\) is marked, then so is the floor of \(\cS_n\) in which it is contained. For \(m\le n\) the floors of a tower \(S\in\cS_n\) are divided into copies of towers of \(\cS_m\). We call such a copy \emph{free} if none of its floors is marked. The number of the copies of \(S\in\cS_n\) in \(S'\in\cS_N\) is the number of points that a fibre of \(S'\) has in a floor of \(S\). By Lemma~\ref{l:basic} (a) this number is at least \(|S'|/H\) for large \(N\), with an \(H\) that depends only on \(n\), and by (b) at most \(|S'|/(2H)\) floors of \(S'\) are marked, while \(|S'|\ge2H\). So we can pass to a subsequence such that for all \(n\ge0\), \(S\in\cS_n\) and \(S'\in\cS_{n+1}\)
\begin{equation}\label{eq:free}
\begin{gathered}
\text{the number of the free copies of }S\text{ in }S'\text{ is at least }1\\[-2pt]
\text{and at least the number of the marked floors of }S'.
\end{gathered}
\end{equation}

\emph{Construction.} For every \(n\) and every \(S\in\cS_n\) that has a marked floor we shall define a map \(t_n\) of the set of the floors of \(S\) onto the set of the marked floors of \(S\) with \(t_n(B)=B\) for all marked floors \(B\). Let \(P'_n\) be the equivalence relation for which two points in the same fibre of a tower \(S\in\cS_n\) are equivalent if \(S\) has no marked floor, or if \(t_n\) has the same value for the floors in which they lie. Different fibres are not related.

For \(n=0\) we choose any such maps. Let \(t_n\) be defined, and let \(S'\in\cS_{n+1}\) be a tower that has a marked floor. By \eqref{eq:free} we can choose for every \(S\in\cS_n\) a map of the set of the free copies of \(S\) in \(S'\) onto the set of the marked floors of \(S'\). If \(B\) is a floor in a free copy \(C\), let \(t_{n+1}(B)\) be the image of \(C\). Now let \(B\) be a floor in a copy \(C\) of \(S\in\cS_n\) that is not free, and let \(A\) be the floor of \(S\) that contains \(B\). Then \(S\) has a marked floor. Let \(B'\) be the floor in \(C\) that is contained in \(t_n(A)\). If \(B'\) is marked, let \(t_{n+1}(B)=B'\). If not, let \(C_l\) for \(l\le n\) be the copy of a tower of \(\cS_l\) in \(S'\) to which \(B'\) belongs. So \(C_0\subseteq C_1\subseteq\dots\subseteq C_n=C\). Let \(l\) be the smallest number for which \(C_l\) is not free, and let \(t_{n+1}(B)\) be the first marked floor in \(C_l\), for an order of the floors of \(S'\) that is fixed once and for all.

If \(B\) is marked, then so is \(A\), and \(t_n(A)=A\), \(B'=B\) and \(t_{n+1}(B)=B\), as required. The value \(t_{n+1}(B)\) depends only on \(C\) and, if \(C\) is not free, on \(t_n(A)\). So \(P'_n\subseteq P'_{n+1}\). The classes of \(P'_n\) are the fibres of a tower partition, whose towers are formed by the floors of a tower of \(\cS_n\) with the same value of \(t_n\). So \(P'=\bigcup_nP'_n\) is an AF relation.

\emph{\(P'\) is minimal.} Let \(n\ge0\). By \eqref{eq:free} and the choice of \(t_{n+1}\) on the free copies every class of \(P'_{n+1}\) contains a fibre of every tower of \(\cS_n\). So it meets all floors of \(\cS_n\).

\emph{\(Y\) is \(P'\)-sparse.} If \(y,z\in Y\) are equivalent for \(P'_n\), then they lie in marked floors with the same value of \(t_n\). So they lie in the same floor and in the same fibre, and \(y=z\).

\emph{\(P=P'\vee P|_Y\).} Let \(c\) be a fibre of \(\cS_m\). For \(n\ge m\) let \(c_n\) be the set of the points of \(c\) that lie in marked floors of \(\cS_n\). We show by induction on \(n\):
\begin{enumerate}[label=\textup{(\roman*)}]
\item if \(c_n\ne\emptyset\), then every point of \(c\) is \(P'_n\)-equivalent to a point of \(c_n\);
\item if \(c_n=\emptyset\), then all points of \(c\) are \(P'_n\)-equivalent to each other.
\end{enumerate}
For \(n=m\) this is clear. Let it be true for \(n\). The floors of \(\cS_{n+1}\) that contain the points of \(c\) form a copy \(C'\) of a tower of \(\cS_m\) in a tower \(S'\in\cS_{n+1}\), and \(C'\) is contained in a copy \(C\) of a tower of \(\cS_n\). If \(C\) is free, or if \(c_n=\emptyset\), then all points of \(c\) are \(P'_{n+1}\)-equivalent, and \(c_{n+1}=\emptyset\). So let \(C\) be not free and \(c_n\ne\emptyset\). Every point of \(c\) is \(P'_n\)-equivalent to some \(z\in c_n\). Let \(B\) be the floor of \(S'\) that contains \(z\). It is contained in a marked floor \(A\) of \(\cS_n\), and so \(B'=B\) in the definition of \(t_{n+1}(B)\), and among the copies \(C_0\subseteq\dots\subseteq C_n\) in this definition we have \(C_m=C'\). If \(c_{n+1}\ne\emptyset\), then \(C'\) is not free, so \(t_{n+1}(B)\) is a marked floor in \(C'\), and \(z\) is \(P'_{n+1}\)-equivalent to a point of \(c_{n+1}\). If \(c_{n+1}=\emptyset\), then \(C'\) is free. So the smallest \(C_l\) that is not free contains \(C'\), and it is the same for all \(z\in c_n\). Then \(t_{n+1}(B)\) is the same for all \(z\in c_n\), and all points of \(c\) are \(P'_{n+1}\)-equivalent.

Since \(Y\) is closed and the diameters of the floors tend to \(0\), we have \(c_n=c\cap Y\) for large \(n\). Let \((x,y)\in P\), and let \(c\) be a fibre of some \(\cS_m\) that contains \(x\) and \(y\). If \(c\cap Y=\emptyset\), then \((x,y)\in P'\) by (ii). If not, then by (i) \(x\) and \(y\) are \(P'\)-equivalent to points of \(c\cap Y\), and these are \(P|_Y\)-equivalent.
\end{proof}

\section{The absorption theorem}\label{sec:absorption}

\begin{lemma}\label{l:copies}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), and let \(Y\subseteq X\) be a closed \(P\)-null set. There is a continuous injective map \(\theta:\seqs\to X\) with \((\theta(a),\theta(b))\in P\) if and only if \((a,b)\in E_0\), such that \(\theta(\seqs)\) is \(P\)-null and does not meet \(P[Y]\).
\end{lemma}

\begin{proof}
Let \(P\) be defined by \(\cS_0,\cS_1,\dots\). We use the words \emph{marked} and \emph{free} as in the last proof. By Lemma~\ref{l:basic} we can pass to a subsequence such that every tower of \(\cS_n\) contains at least three free copies of every tower of \(\cS_{n-1}\), \(n\ge1\). We choose towers \(S_n\in\cS_n\), \(n\ge0\), a floor \(A_\emptyset\) of \(S_0\), and two different free copies \(C_n^0\), \(C_n^1\) of \(S_{n-1}\) in \(S_n\) for \(n\ge1\). For a word \(w=w_1\dots w_n\) in the letters \(0,1\) let \(A_w\) be the floor in \(C_n^{w_n}\) that is contained in \(A_{w_1\dots w_{n-1}}\). For \(a\in\seqs\) let \(\theta(a)\) be the point in the intersection of the floors \(A_{a_1\dots a_n}\), \(n\ge0\). The map \(\theta\) is continuous, and it is injective, since \(A_{w0}\) and \(A_{w1}\) are disjoint.

Let \(a_m=b_m\) for all \(m>n\). The floors \(A_{a_1\dots a_n}\) and \(A_{b_1\dots b_n}\) belong to the same tower \(S_n\). Let \(z\) be the point of the second one that lies in the same fibre of \(\cS_n\) as \(\theta(a)\). For \(m>n\) the floor of \(S_m\) that contains \(z\) belongs to the same copy of \(S_{m-1}\) as \(A_{a_1\dots a_m}\), that is, to \(C_m^{b_m}\). By induction \(z\in A_{b_1\dots b_m}\) for all \(m\ge n\), and \(z=\theta(b)\). Conversely, if \(\theta(a)\) and \(\theta(b)\) lie in the same fibre of \(\cS_n\), then for \(m>n\) the floors \(A_{a_1\dots a_m}\) and \(A_{b_1\dots b_m}\) belong to the same copy of \(S_{m-1}\) in \(S_m\), and so \(a_m=b_m\).

The fibre of \(\cS_n\) through \(\theta(a)\) lies in the floors of a free copy in \(S_{n+1}\), and so it does not meet \(Y\). Hence \(\theta(a)\notin P[Y]\). Finally \(\mu(A_w)\le1/|S_n|\) for \(P\)-invariant \(\mu\) and words of length \(n\), and \(|S_n|\ge3^n\). So \(\mu(\theta(\seqs))\le2^n/3^n\) for all \(n\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:F}}]
\emph{Reduction.} By Proposition~\ref{p:splitting} there is a minimal AF relation \(P'\subseteq P\) for which \(Y\) is sparse such that \(P=P'\vee P|_Y\), and then \(P\vee Q=P'\vee Q\). Suppose that the theorem is proved for relations \(P\) for which \(Y\) is sparse. We apply it to \(P'\) and \(Q\), and to \(P'\) and \(P|_Y\), which embeds continuously into \(E_0\) by Lemma~\ref{l:AFinE0}. So \(P\vee Q\cong P'\cong P\).

\emph{Copies of \(Q\).} Now let \(Y\) be \(P\)-sparse, and let \(f:Y\to\seqs\) be a continuous embedding of \(Q\) into \(E_0\). By Lemma~\ref{l:basic} (c) \(Y\) is \(P\)-null. Let \(\theta\) be as in Lemma~\ref{l:copies}. All classes of \(E_0\) are countable and dense. So there are sequences \(v_1,v_2,\dots\in\seqs\), no two of which are equivalent for \(E_0\) and none of which is eventually \(0\), such that \(v_i\) begins with \(i\) zeros. For \(y\in Y\) and \(i\ge1\) let \(u_i(y)\) be the sequence that consists of \(i\) zeros followed by \(f(y)\), and let
\[
e_i(y)=\theta\bigl(u_i(y)_1,(v_i)_1,u_i(y)_2,(v_i)_2,\dots\bigr),\qquad x_\infty=\theta(0,0,0,\dots) .
\]
The maps \(e_i:Y\to X\) are continuous and injective, and
\begin{equation}\label{eq:copies}
(e_i(y),e_k(z))\in P\iff i=k\text{ and }(y,z)\in Q;\qquad(e_i(y),x_\infty)\notin P .
\end{equation}
For \(i\to\infty\) the sets \(Y_i=e_i(Y)\) converge to \(x_\infty\). So \(L'=\{x_\infty\}\cup\bigcup_{i\ge1}Y_i\) is closed. Let \(L=Y\cup L'\), \(e_0=\id_Y\), \(Y_0=Y\), and let \(Q_i\) be the image of \(Q\) under \(e_i\), a relation on \(Y_i\). The set \(L'\) is \(P\)-null and does not meet \(P[Y]\). So \(L\) is \(P\)-null, and since \(Y\) is \(P\)-sparse, two different points of \(L\) are \(P\)-equivalent if and only if they are \(Q_i\)-equivalent for some \(i\ge1\).

\emph{Hilbert's hotel.} We apply Proposition~\ref{p:splitting} to \(P\) and \(L\). There is a minimal AF relation \(P''\subseteq P\) for which \(L\) is sparse such that
\[
P=P''\vee P|_L=P''\vee Q_1\vee Q_2\vee\cdots,\qquad P\vee Q=P''\vee Q_0\vee Q_1\vee Q_2\vee\cdots.
\]
The map \(\sigma:L\to L'\) with \(\sigma(e_i(y))=e_{i+1}(y)\) for \(i\ge0\), \(y\in Y\), and \(\sigma(x_\infty)=x_\infty\) is a homeomorphism, and it carries \(Q_i\) onto \(Q_{i+1}\). Both \(L\) and \(L'\) are \(P''\)-sparse. By Theorem~\ref{t:extension} there is a homeomorphism \(h\) of \(X\) that extends \(\sigma\) and carries \(P''\) onto \(P''\). So it carries \(P\vee Q\) onto \(P''\vee Q_1\vee Q_2\vee\cdots=P\).
\end{proof}

There is also a version of the theorem for countably many closed sets.

\begin{corollary}\label{c:countable}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), let \(Y_1,Y_2,\dots\) be closed \(P\)-null sets, and let \(R\) be an equivalence relation on \(X\) with \(P\subseteq R\subseteq P\cup\bigcup_n(Y_n\times Y_n)\). Then \(R\cong P\) if and only if \(R\) embeds continuously into \(E_0\).
\end{corollary}

\begin{proof}
If \(R\cong P\), then \(R\) embeds continuously into \(E_0\) by Lemma~\ref{l:AFinE0}. Conversely let \(f:X\to\seqs\) be a continuous embedding of \(R\) into \(E_0\). Let \(V_1,V_2,\dots\) be disjoint nonempty clopen sets that converge to a point \(x_0\) that does not belong to any of them. By Lemma~\ref{l:basic} (d) there are continuous injective maps \(g_n:Y_n\to V_n\) with \((x,g_n(x))\in P\) for all \(x\in Y_n\). The set \(Y=\{x_0\}\cup\bigcup_ng_n(Y_n)\) is closed and \(P\)-null, since \(P\)-invariant probability measures have no atoms, by Lemma~\ref{l:basic} (c). If \((x,y)\in R\setminus P\), then \(x,y\in Y_n\) for some \(n\), and \((g_n(x),g_n(y))\in R|_Y\). So \(R=P\vee R|_Y\). The relation \(R|_Y\) contains \(P|_Y\), and the restriction of \(f\) to \(Y\) is a continuous embedding of \(R|_Y\) into \(E_0\). By Theorem~\ref{thm:F} we have \(R\cong P\).
\end{proof}

For finitely many pairs the following corollary is \cite[Corollary~4.17]{GPS04}. For countably many pairs it can also be deduced from Matui's theorem, if one chooses the point \(x_0\) of the proof outside of the classes of all points \(a_k\) and \(b_k\).

\begin{corollary}\label{c:pairs}
Let \(P\) be a minimal AF relation on a Cantor set \(X\), and let \(a_1,b_1,a_2,b_2,\dots\) be any points of \(X\). The equivalence relation that is generated by \(P\) and the pairs \((a_k,b_k)\), \(k\ge1\), is isomorphic to \(P\).
\end{corollary}

\begin{proof}
Let \(R\) be this relation. We can assume that \((a_k,b_k)\notin P\) for all \(k\). Let \(V_1,V_2,\dots\) be disjoint nonempty clopen sets that converge to a point \(x_0\) that does not belong to any of them. Since the classes of \(P\) are dense, there are points \(a_k'\in V_k\cap P[a_k]\) and \(b_k'\in V_k\cap P[b_k]\). The set \(Y=\{x_0,a_1',b_1',a_2',b_2',\dots\}\) is closed. It is countable, and so it is \(P\)-null by Lemma~\ref{l:basic} (c). We have \(R=P\vee R|_Y\). The relation \(R|_Y\) embeds continuously into \(E_0\): we assign to its classes different classes of \(E_0\); since these are dense, we can choose different sequences \(f(y)\), \(y\in Y\), in the assigned classes such that \(f(a_k')\) and \(f(b_k')\) converge to \(f(x_0)\). So Theorem~\ref{thm:F} applies.
\end{proof}

\section{The criterion}\label{sec:criterion}

\begin{proof}[Proof of the first part of Theorem~\textup{\ref{thm:E}}]
If \(R\) is affable, then it embeds continuously into \(E_0\) by Lemma~\ref{l:AFinE0}. Conversely suppose that \(R\) embeds continuously into \(E_0\).

\emph{The relation \(P\).} Let \(K_1\subseteq K_2\subseteq\cdots\) be balls such that every compact subset of \(R\) is contained in one of them. By Lemma~\ref{l:coarser} there are tilings \(\cT_1\subseteq\cT_2\subseteq\cdots\) such that all tiles of \(\cT_n\) are \((K_n,\frac1{n+1})\)-invariant. Let \(P=\bigcup_n\cT_n\). This is an AF relation, and it is an open subset of \(R\). It is minimal: if \(V\subseteq X\) is a nonempty clopen set, then since \(R\) is minimal and \(X\) is compact there is an \(n\) such that all sets \(K_nx\) meet \(V\), and every tile of \(\cT_n\) contains such a set.

\emph{The sets \(Y_n\).} For \(n\ge1\) let \(Y_n=\{x\in X:K_nx\not\subseteq P[x]\}\). This is the image of the compact set \(K_n\setminus P\) under a projection, and so it is closed. If \(x\in Y_n\) and \(N\ge n\), then \(K_Nx\not\subseteq\cT_Nx\). So at most the part \(\frac1{N+1}\) of every tile of \(\cT_N\) belongs to \(Y_n\), and \(\mu(Y_n)\le\frac1{N+1}\) for every \(P\)-invariant probability measure \(\mu\). Hence \(Y_n\) is \(P\)-null. If \((x,y)\in R\setminus P\), then \((x,y)\in K_n\) for some \(n\), and \(x\) and \(y\) belong to \(Y_n\). So \(R\cong P\) by Corollary~\ref{c:countable}, and \(R\) is isomorphic to the AF relation of any such sequence of tilings.
\end{proof}

\begin{remark}\label{r:nullset}
The relation \(P\) and the sets \(Y_n\) of this proof exist for every minimal \'etale equivalence relation \(R\) on a Cantor set \(X\) that is almost finite, whether \(R\) embeds into \(E_0\) or not. By \cite[Theorem~4.8]{GPS04} there is a minimal homeomorphism \(T\) of \(X\) with \(R_T=P\). So every orbit of \(T\) is contained in a class of \(R\), and it is equal to this class outside the set \(Z=\bigcup_nY_n\). The set \(Z\) is a union of classes of \(R\), because \(x\notin Z\) means that \(R[x]=P[x]\), and \(\mu(Z)=0\) for all \(\mu\in M(T)\). Hence \(M(T)\) is also the set of the \(R\)-invariant probability measures. With the theorem of Glasner and Liu \cite[Theorem~E]{GlL26} we get: for every free minimal action of a countably infinite amenable group \(G\) on a Cantor set \(X\) there is a minimal homeomorphism \(T\) of \(X\) with \(M(T)=M(G)\) whose orbits are contained in orbits of \(G\), and equal to them outside a \(G\)-invariant set that has measure zero for all \(\mu\in M(G)\). Compare \cite[Theorem~C]{GlL26} and, for Borel maps \(T\), \cite[Corollary~6.23]{ElN26}.
\end{remark}

\section{Relations of finite dimension}\label{sec:dimension}

The following proposition is a lemma of Gao and Jackson, see \cite[Lemma~3.7]{ScS24}, for \'etale equivalence relations. For free actions of increasing unions of groups the next one is \cite[Theorem~2.35]{KaJ26}, and in the Borel setting \cite[Theorem~7.3]{CJMST}. We give short proofs.

\begin{proposition}\label{p:liminf}
Let \(R\) be an \'etale equivalence relation on a Cantor set \(X\), and let \(F_1,F_2,\dots\) be tilings such that every \((x,y)\in R\) belongs to \(F_n\) for all but finitely many \(n\). Then \(R\) embeds continuously into \(E_0\).
\end{proposition}

\begin{proof}
Any two points of a set \(F_nx\cup F_{n+1}x\) form a pair in the compact open set \(F_nF_{n+1}\cup F_{n+1}F_n\). This set without the diagonal is compact, and as a subset of \(X\times X\) it does not meet the diagonal. So there are partitions \(\cQ_1,\cQ_2,\dots\) of \(X\) into finitely many clopen sets, each of which refines the one before, such that the sets of \(\cQ_n\) have a diameter less than \(\frac1n\) and contain at most one point of every set \(F_nx\cup F_{n+1}x\). Let \(q_n(x)\) be the set of \(\cQ_n\) that contains \(x\). Let \(v_n(x)\) be the pair that consists of the set of all \(q\in\cQ_n\) that meet \(F_nx\) and of the set of all \(q\in\cQ_n\) that meet \(F_{n+1}x\). The map \(f=(q_1,v_1,v_2,\dots)\) into a product of finite sets is continuous. If \((x,y)\in R\), then \(F_nx=F_ny\) for all large \(n\), and so \(f(x)\) and \(f(y)\) are equal from some place on.

Conversely let \(v_n(x)=v_n(y)\) for all \(n\ge N\). Since \(x\in F_nx\) and \(x\in F_{n+1}x\), the set \(q_n(x)\) contains a point of \(F_ny\) and a point of \(F_{n+1}y\). It contains only one point of \(F_ny\cup F_{n+1}y\). So for every \(n\ge N\) there is a point \(z_n\in F_ny\cap F_{n+1}y\cap q_n(x)\), and it is the only point of \(F_ny\cup F_{n+1}y\) in \(q_n(x)\). Since \(z_{n+1}\in F_{n+1}y\cap q_{n+1}(x)\) and \(q_{n+1}(x)\subseteq q_n(x)\), we have \(z_{n+1}=z_n\). So \(z_N\in q_n(x)\) for all \(n\ge N\), and \(z_N=x\). Hence \(x\in F_Ny\) and \((x,y)\in R\). If also \(N=1\) and \(q_1(x)=q_1(y)\), then \(z_1=y\), because \(y\in F_1y\cap q_1(x)\), and so \(x=y\).
\end{proof}

We say that a set \(U\subseteq X\) \emph{divides} a set \(A\subseteq X\) if \(\emptyset\ne A\cap U\ne A\), and a family of sets divides \(A\) if one of its members does. If \(U\) divides \(A\) and \(A\subseteq A'\), then \(U\) divides \(A'\). For a ball \(K\) and a clopen set \(U\) let \([U]_K\) be the equivalence relation on \(U\) that is generated by \(K\cap(U\times U)\). We say that it is \emph{bounded} if it is contained in a compact subset of \(R\). Then its classes have a bounded size, and so it is compact and open.

\begin{lemma}\label{l:shifted}
Let \(R\) be an \'etale equivalence relation on a Cantor set \(X\) with dynamic asymptotic dimension at most \(d\), let \(K\) be a ball and \(D\in\NN\). There are coverings \(\cV_j=(V_{0,j},\dots,V_{d,j})\), \(0\le j\le D\), of \(X\) by clopen sets such that all relations \([V_{i,j}]_K\) are bounded and such that for every \(x\in X\) and every \(i\) there is at most one \(j\) for which \(V_{i,j}\) divides \(Kx\).
\end{lemma}

\begin{proof}
Let \(U_0,\dots,U_d\) be a covering of \(X\) by clopen sets for which the relations \([U_i]_{K^{4D+1}}\) are bounded, and let \(V_{i,j}=K^{2j}U_i\). If \(x,y\in V_{i,j}\) and \((x,y)\in K\), then there are \(u,u'\in U_i\) with \(x\in K^{2j}u\), \(y\in K^{2j}u'\), and \((u,u')\in K^{4j+1}\). So \([V_{i,j}]_K\subseteq K^{2j}[U_i]_{K^{4D+1}}K^{2j}\). If \(Kx\) meets \(V_{i,j}\), then \(Kx\subseteq K^2V_{i,j}\subseteq V_{i,j'}\) for all \(j'>j\). So at most for the smallest \(j\) for which \(V_{i,j}\) meets \(Kx\) can \(V_{i,j}\) divide \(Kx\).
\end{proof}

\begin{proposition}\label{p:dimension}
Let \(R\) be an \'etale equivalence relation on a Cantor set \(X\) that is the union of an increasing sequence of open subrelations with finite dynamic asymptotic dimension. Then there are tilings \(F_0,F_1,\dots\) as in Proposition~\textup{\ref{p:liminf}}.
\end{proposition}

\begin{proof}
There are balls \(K_0\subseteq K_1\subseteq\cdots\) whose union is \(R\) and open subrelations \(R_0\subseteq R_1\subseteq\cdots\) with \(K_n\subseteq R_n\) such that \(R_n\) has dynamic asymptotic dimension at most \(d_n\in\NN\), since every ball is contained in one of the given subrelations. We can enlarge the balls during the construction, as long as \(K_n\subseteq R_n\), and we assume that \(K_n^2\subseteq K_{n+1}\). We construct finite coverings \(\cV_{n,j}\) of \(X\) by clopen sets, \(n\ge0\), \(0\le j\le d_{n+1}+1\), such that the following holds, where \(\cU_n=\cV_{n,j}\) for \(j=d_{n+1}+1\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every \(V\in\cV_{n,j}\) the relation \([V]_{K_n^2}\) is bounded in \(R_n\), and it is contained in \(K_{n+1}\).
\item For all \(k\le n\) and \(x\in X\) at most \(d_k+1\) of the coverings \(\cU_k,\cU_{k+1},\dots,\cU_{n-1}\) and \(\cV_{n,j}\), \(0\le j\le d_{n+1}+1\), divide \(K_kx\).
\end{enumerate}

For \(n=0\) we apply Lemma~\ref{l:shifted} to \(R_0\), \(K_0^2\) and \(D=d_1+1\) and enlarge \(K_1\) such that (i) holds. If \(\cV_{0,j}\) divides \(K_0x\), then a member \(V_{i,j}\) of it divides \(K_0^2x\), and for every \(i\le d_0\) this happens for at most one \(j\). So (ii) holds.

Let the coverings be constructed for \(n-1\), \(n\ge1\). We apply Lemma~\ref{l:shifted} to \(R_n\), the ball \(K_n^4\) and \(D=d_{n+1}+1\) and get coverings \((\bar V_{0,j},\dots,\bar V_{d_n,j})\), \(0\le j\le D\). For \(0\le i\le d_n\) let \(V_{i,j}\) be the union of all classes of the relations \([V]_{K_{n-1}^2}\) with \(V\in\cV_{n-1,i}\) that meet \(\bar V_{i,j}\), and let \(\cV_{n,j}=(V_{0,j},\dots,V_{d_n,j})\). Since \(\cV_{n-1,i}\) covers \(X\) and by (i) for \(n-1\)
\begin{equation}\label{eq:between}
\bar V_{i,j}\subseteq V_{i,j}\subseteq K_n\bar V_{i,j} .
\end{equation}
So \(\cV_{n,j}\) is a covering by clopen sets, and as in the last proof \([V_{i,j}]_{K_n^2}\subseteq K_n[\bar V_{i,j}]_{K_n^4}K_n\). We enlarge \(K_{n+1}\) such that (i) holds. Moreover by \eqref{eq:between}
\begin{equation}\label{eq:injective}
\text{for all }k\le n,\ x\in X\text{ and }i\text{ there is at most one }j\text{ for which }V_{i,j}\text{ divides }K_kx .
\end{equation}
For if \(y\in K_kx\cap V_{i,j}\) and \(z\in K_kx\setminus V_{i,j}\), then \(y\in K_nv\) with \(v\in\bar V_{i,j}\), and \(v\in K_n^2x\), while \(z\in K_n^2x\setminus\bar V_{i,j}\). So \(\bar V_{i,j}\) divides \(K_n^2x\), and then also \(K_n^4x\), and this happens for at most one \(j\).

For \(k=n\) (ii) follows from \eqref{eq:injective}. Let \(k<n\) and \(x\in X\). Let \(J\) be the set of all \(j\) for which \(\cV_{n,j}\) divides \(K_kx\), and \(I\) the set of all \(i\le d_n\) for which \(\cV_{n-1,i}\) divides \(K_kx\). For \(j\in J\) we choose an \(i=\iota(j)\) for which \(V_{i,j}\) divides \(K_kx\). Then \(K_kx\) contains a point \(y\) of a class \(C\subseteq V_{i,j}\) of \([V]_{K_{n-1}^2}\), \(V\in\cV_{n-1,i}\), and a point that does not belong to \(C\). If \(K_kx\) were contained in \(V\), then it would be contained in \(C\), since \((y,z)\in K_k^2\) for all \(y,z\in K_kx\). So \(V\) divides \(K_kx\), and \(i\in I\). By \eqref{eq:injective} the map \(\iota\) is injective. So \(|J|\le|I|\), and (ii) for \(n\) follows from (ii) for \(n-1\), where \(\cU_{n-1}\) and the coverings \(\cV_{n-1,i}\), \(i\le d_n\), are counted.

Now let \(F_n\) be the set of all \((x,y)\in R\) such that for every \(U\in\cU_n\) either \(x,y\notin U\) or \((x,y)\in[U]_{K_n^2}\). This is a tiling. Let \((x,y)\in R\). There is a \(k\) with \((y,x)\in K_k\). If \(n\ge k\) and \(\cU_n\) does not divide \(K_kx\), then every \(U\in\cU_n\) contains \(K_kx\) or does not meet it, and so \((x,y)\in F_n\). By (ii) this holds for all but at most \(d_k+1\) numbers \(n\ge k\).
\end{proof}

The second part of Theorem~\ref{thm:E} follows from Propositions~\ref{p:liminf} and~\ref{p:dimension} and the first part.

\section{Actions of groups}\label{sec:groups}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
The relation \(R_G\) is a minimal \'etale equivalence relation, and it is almost finite. If \(R_G=R_T\) for a minimal homeomorphism \(T\), then \(R_G\) is affable by \cite[Theorem~4.16]{GPS04}, and it embeds continuously into \(E_0\) by Theorem~\ref{thm:E}. Conversely, if \(R_G\) embeds continuously into \(E_0\), then it is affable, and by \cite[Theorem~4.8]{GPS04} there are a minimal homeomorphism \(\varphi\) of a Cantor set \(Z\) and a homeomorphism \(h\) of \(X\) onto \(Z\) that carries \(R_G\) onto \(R_\varphi\). Then \(T=h^{-1}\varphi h\) has the same orbits as \(G\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}}]
By \cite[Theorem~1.4]{CJMST} the action is almost finite. The group \(G\) is the union of an increasing sequence of finitely generated subgroups \(H_n\), and \(R_G\) is the union of the open subrelations \(R_{H_n}\). So the theorem follows from Theorems~\ref{thm:E} and~\ref{thm:A}.
\end{proof}

\begin{proof}[Proof of Corollaries~\textup{\ref{cor:C}} and~\textup{\ref{cor:D}}]
Virtually polycyclic groups are amenable, and a group is amenable if its finitely generated subgroups are. So the first part of Corollary~\ref{cor:C} follows from Theorem~\ref{thm:B} and \cite[Theorem~1.3]{CJMST}. Let \(G\) be abelian, and let \(G\) act minimally on \(X\). For \(g\in G\) the set of the fixed points of \(g\) is closed and invariant. So it is empty, or \(g\) acts trivially. Hence the quotient of \(G\) by the elements that act trivially acts freely, and it is infinite, because \(X\) is infinite.

If a homeomorphism \(T\) has the same orbits as \(G\), then \(M(T)=M(G)\). For let \(g\in G\). The sets \(A_k=\{x:gx=T^kx\}\), \(k\in\ZZ\), form a partition of \(X\) into closed sets, and so \(\mu(gA)=\sum_k\mu(T^k(A\cap A_k))=\mu(A)\) for \(\mu\in M(T)\) and all Borel sets \(A\). The other inclusion is proved in the same way. In particular an orbit equivalence carries \(M(G_1)\) onto \(M(G_2)\). So Corollary~\ref{cor:D} follows from Theorem~\ref{thm:B} and \cite[Theorem~2.2]{GPS95}.
\end{proof}

\section{The theorem of Giordano, Putnam and Skau}\label{sec:GPS}

Giordano, Putnam and Skau proved that two minimal homeomorphisms of Cantor sets are orbit equivalent if and only if a homeomorphism carries the invariant probability measures of one onto those of the other, and the same for minimal AF relations \cite[Theorems~2.2 and~2.3]{GPS95}. Other proofs are due to Putnam \cite{Put10}, to Hamachi, Keane and Yuasa \cite{HKY11}, and to Melleray and Robert \cite{MeR23}, completed by Melleray \cite{Mel26}. Elliott, Li and Niu \cite[Theorems~B and~C]{ELN26} have recently extended the theorem, together with the statement on uniform limits after Corollary~\ref{cor:D}, to many homeomorphisms that are not minimal. We used the theorem of Giordano, Putnam and Skau in the proof of Corollary~\ref{cor:D}. Now we show how it follows from Theorem~\ref{thm:F}. As in \cite{Put10,MeR23} we enlarge the relation until clopen sets with the same measures can be mapped onto each other. By Corollary~\ref{c:pairs} this can be done by gluing countably many pairs of classes, and we need not care where these pairs lie, nor whether the enlarged relation is AF with its natural topology. Then we show that the two enlarged relations contain isomorphic AF relations, from which they arise by gluing along null sets; there is a similar step in \cite[Section~7]{ELN26}.

The orbit relations of minimal homeomorphisms are affable \cite[Theorem~4.16]{GPS04}; the proof there does not use the theorem that we want to prove. And an isomorphism of affable relations carries the invariant measures onto each other, as in the proof of Corollary~\ref{cor:D}. So it is enough to prove the following theorem. For an AF relation \(P\) let \(M(P)\) be the set of the \(P\)-invariant probability measures.

\begin{theorem}[Giordano, Putnam, Skau]\label{t:GPS}
Let \(P\) and \(P'\) be minimal AF relations on Cantor sets \(X\) and \(X'\), and let \(\chi\) be a homeomorphism of \(X\) onto \(X'\) that carries \(M(P)\) onto \(M(P')\). Then \(P\cong P'\).
\end{theorem}

If \(R\) is an \'etale equivalence relation on \(X\), then we call a homeomorphism \(\gamma\) between clopen subsets of \(X\) an \emph{\(R\)-map} if the set of all pairs \((\gamma(x),x)\) is a compact open subset of \(R\).

\begin{lemma}\label{l:saturated}
Let \(P\) be a minimal AF relation on a Cantor set \(X\). There is an \'etale equivalence relation \(R\) on \(X\) that contains \(P\) as an open subset such that \(R\cong P\), such that \(K\setminus P\) is countable for every compact \(K\subseteq R\), and such that for any two nonempty clopen sets \(U\) and \(V\) with \(\mu(U)=\mu(V)\) for all \(\mu\in M(P)\) there is an \(R\)-map of \(U\) onto \(V\).
\end{lemma}

\begin{proof}
Let \(P\) be defined by \(\cS_0,\cS_1,\dots\). First we note two facts. If \(U\) and \(V\) are clopen sets with \(\mu(U)<\mu(V)\) for all \(\mu\in M(P)\), then there is a \(P\)-map of \(U\) onto a clopen subset of \(V\); for minimal homeomorphisms this is \cite[Lemma~2.5]{GlW95}. For if \(n\) is large, then every fibre of \(\cS_n\) has more points in \(V\) than in \(U\); otherwise a limit point of the uniform probability measures on fibres \(c_n\) of \(\cS_n\) with \(|c_n\cap U|\ge|c_n\cap V|\) would be a measure in \(M(P)\) that contradicts the hypothesis. And by Lemma~\ref{l:basic} (b) and (c) every point has clopen neighbourhoods \(W\) for which \(\sup\{\mu(W):\mu\in M(P)\}\) is as small as we like, while \(\inf\{\mu(W):\mu\in M(P)\}>0\) for every nonempty clopen set \(W\) by Lemma~\ref{l:basic} (a).

\emph{One pair of sets.} Let \(S\) be an \'etale equivalence relation on \(X\) that contains \(P\) as an open subset such that \(S\setminus P\) is countable, and let \(U\) and \(V\) be nonempty clopen sets with \(\mu(U)=\mu(V)\) for all \(\mu\in M(P)\). Since the classes of \(S\) are countable, there are \(a\in U\) and \(b\in V\) with \((a,b)\notin S\). As in \cite[Proposition~2.6]{GlW95} and \cite[Lemma~3.4]{MeR23}, where the two points lie in one class, we construct clopen neighbourhoods \(U=U_0\supseteq U_1\supseteq\cdots\) of \(a\) and \(V=V_0\supseteq V_1\supseteq\cdots\) of \(b\) with intersections \(\{a\}\) and \(\{b\}\) such that \(\mu(U_n)=\mu(V_n)\) for all \(\mu\in M(P)\) and such that there are \(P\)-maps \(\gamma_n\) of \(U_n\setminus U_{n+1}\) onto \(V_n\setminus V_{n+1}\). Let \(U_n\) and \(V_n\) be given, and let \(n\) be even. We choose a clopen neighbourhood \(U_{n+1}\subsetneq U_n\) of \(a\), as small as we like, and a clopen neighbourhood \(V'\subseteq V_n\) of \(b\) with \(\mu(V')<\mu(U_{n+1})\) for all \(\mu\in M(P)\). Then \(\mu(U_n\setminus U_{n+1})<\mu(V_n\setminus V')\), and there is a \(P\)-map \(\gamma_n\) of \(U_n\setminus U_{n+1}\) onto a clopen subset of \(V_n\setminus V'\). Let \(V_{n+1}\) be the complement of this subset in \(V_n\). For odd \(n\) we exchange the roles of \(U_n\) and \(V_n\).

Let \(\gamma(a)=b\) and \(\gamma=\gamma_n\) on \(U_n\setminus U_{n+1}\). This is a homeomorphism of \(U\) onto \(V\). Let \(S^+\) be the equivalence relation that is generated by \(S\) and \((a,b)\). Its new elements are the pairs in \(S[b]\times S[a]\) and in \(S[a]\times S[b]\). Let \((y,z)\in S[b]\times S[a]\). There are \(S\)-maps \(\alpha\) and \(\beta\) on neighbourhoods of \(z\) and \(b\) with \(\alpha(z)=a\) and \(\beta(b)=y\). Since \(S\) is \'etale, any other choice gives the same maps near these points. So the homeomorphism \(\beta\gamma\alpha\) is determined near \(z\), and away from \(z\) its graph is an open subset of \(S\). Hence \(S^+\) is an \'etale equivalence relation with the topology for which \(S\) is an open subset with its own topology and the sets of the pairs \((\beta\gamma\alpha(x),x)\), \(x\) near \(z\), and of the inverse pairs are neighbourhoods of \((y,z)\) and \((z,y)\). This topology is finer than that of \(X\times X\), and so it is Hausdorff. The multiplication is continuous: near the product of a new element and an element of \(S\) one composes \(\beta\gamma\alpha\) with an \(S\)-map, and near the product of two new elements \(\gamma\) and \(\gamma^{-1}\) cancel, so that an \(S\)-map remains. For this topology \(\gamma\) is an \(S^+\)-map, and \(S^+\setminus P\) is countable.

\emph{All pairs.} There are only countably many pairs of clopen sets. So we get a sequence \(P=S_0\subseteq S_1\subseteq\cdots\) of \'etale equivalence relations, each of which is an open subset of the next one, such that \(S_k\setminus P\) is countable, \(S_k\) is generated by \(S_{k-1}\) and one pair of points, and for every pair \(U,V\) as in the lemma there is an \(S_k\)-map of \(U\) onto \(V\) for some \(k\). Let \(R=\bigcup_kS_k\), with the topology for which all \(S_k\) are open subsets with their own topology. This is an \'etale equivalence relation. Every compact subset of \(R\) is contained in some \(S_k\), and \(R\cong P\) by Corollary~\ref{c:pairs}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:GPS}}]
Let \(R\) be as in Lemma~\ref{l:saturated} for \(P\), and \(R'\) for \(P'\). Every \(R\)-map \(\gamma\) preserves the measures \(\mu\in M(P)\). For the pairs \((\gamma(x),x)\) belong to \(P\) except for a closed countable set of points \(x\), which has the measure \(0\), and away from this set \(\gamma\) is locally a \(P\)-map.

\emph{\(R\) is almost finite.} Let \(P\) be defined by \(\cS_0,\cS_1,\dots\), let \(K\) be a ball in \(R\) and \(\eps>0\). The set \(Y\) of all \(x\) with \(Kx\not\subseteq P[x]\) is closed and countable, and so it is \(P\)-null. By Lemma~\ref{l:basic} (b) there is an \(N\) such that at most the part \(\eps\) of every fibre of \(\cS_N\) lies in the union \(W\) of the floors of \(\cS_N\) that meet \(Y\). The set of all \((y,x)\in K\) with \(x\notin W\) is compact and contained in \(P\). So it is contained in \(R(\cS_n)\) for some \(n\ge N\). If \(c\) is a fibre of \(\cS_n\) and \(x\in c\setminus W\), then \(Kx\subseteq c\). So the fibres of \(\cS_n\) are \((K,\eps)\)-invariant, and \(R(\cS_n)\) is a tiling of \(R\).

\emph{Back and forth.} We follow the proof of Krieger's theorem \cite[Theorem~3.5]{Kri80}. We consider triples \((\cU,\cU',\Phi)\) of tower partitions \(\cU\) of \(X\) and \(\cU'\) of \(X'\) whose maps are \(R\)-maps and \(R'\)-maps and a bijection \(\Phi\) of the floors of \(\cU\) onto the floors of \(\cU'\) that maps towers onto towers and satisfies \(\mu(A)=\mu'(\Phi(A))\) for all floors \(A\) and all \(\mu\in M(P)\), where \(\mu'\) is the image of \(\mu\) under \(\chi\). An example is \(\Phi(X)=X'\). Let such a triple be given, and let \(\cU_1\) be a tower partition of \(X\) whose maps are \(R\)-maps and that refines \(\cU\). We construct a triple \((\cU_1,\cU_1',\Phi_1)\) such that \(\cU_1'\) refines \(\cU'\) and \(\Phi_1\) is compatible with \(\Phi\): if a floor \(B\) of \(\cU_1\) is contained in the floor \(A\) of \(\cU\) and \(\tau\) is a map of \(\cU\) defined on \(A\), then \(\Phi_1(B)\subseteq\Phi(A)\) and \(\Phi_1(\tau(B))=\tau^\Phi(\Phi_1(B))\), where \(\tau^\Phi\) is the map of \(\cU'\) from \(\Phi(A)\) onto \(\Phi(\tau(A))\).

We choose a floor \(A_S\) in every tower \(S\) of \(\cU\). Let \(B_1,\dots,B_p\) be the floors of \(\cU_1\) in \(A_S\). One after the other we find disjoint clopen subsets \(D_1,\dots,D_{p-1}\) of \(\Phi(A_S)\) with \(\mu'(D_i)=\mu(B_i)\) for all \(\mu\in M(P)\): the set \(\chi(B_i)\) has these measures, and they are smaller than those of \(\Phi(A_S)\setminus(D_1\cup\dots\cup D_{i-1})\); so there is a \(P'\)-map of \(\chi(B_i)\) onto a clopen subset of this set. Let \(D_p\) be the rest of \(\Phi(A_S)\). We put \(\Phi_1(B_i)=D_i\) and \(\Phi_1(\tau(B_i))=\tau^\Phi(D_i)\). The floors of a tower \(T\) of \(\cU_1\) that are contained in the sets \(A_S\) have the same measures. So by Lemma~\ref{l:saturated} there are \(R'\)-maps between their images under \(\Phi_1\), and together with the maps of \(\cU'\) they define a tower whose floors are the sets \(\Phi_1(B)\) for the floors \(B\) of \(T\). In this way we get \(\cU_1'\).

We can exchange the roles of \(X\) and \(X'\). A tiling of \(R\) that contains \(R(\cU)\) is of the form \(R(\cU_1)\) with a tower partition \(\cU_1\) that refines \(\cU\) and has floors as small as we like \cite[Corollary~3.5]{GPS04}. So with Lemma~\ref{l:coarser} we get a sequence of triples \((\cU_n,\cU_n',\Phi_n)\), each compatible with the one before, such that for odd \(n\) the floors of \(\cU_n\) have a diameter less than \(\frac1n\) and its fibres are \((K_n,\frac1{n+1})\)-invariant, and for even \(n\) the same holds for \(\cU_n'\) and balls \(K_n'\); here \(K_1\subseteq K_2\subseteq\cdots\) and \(K_1'\subseteq K_2'\subseteq\cdots\) are balls such that every compact subset of \(R\), or of \(R'\), is contained in one of them. The bijections \(\Phi_n\) define an isomorphism of the Boolean algebras of the clopen subsets of \(X\) and \(X'\). It comes from a homeomorphism \(g\) of \(X\) onto \(X'\), and \(g\) carries the relation \(P_*=\bigcup_nR(\cU_n)\) onto \(P_*'=\bigcup_nR(\cU_n')\).

\emph{The end.} The relation \(R\) is minimal, because it contains \(P\). Since \(R\cong P\), it embeds continuously into \(E_0\) by Lemma~\ref{l:AFinE0}. In Section~\ref{sec:criterion} we have shown that \(R\) is then isomorphic to the AF relation of any increasing sequence of tilings whose tiles are more and more invariant. For \(P_*\) these are the tilings \(R(\cU_n)\) with odd \(n\). So \(R\cong P_*\), and in the same way \(R'\cong P_*'\). Hence \(P\cong R\cong P_*\cong P_*'\cong R'\cong P'\).
\end{proof}

\end{document}